\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=25mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Two-Message Post-Quantum Maliciously Secure Silent Random OLE and Beaver Triples over Exponential Residue Rings from Plain LWE},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Silent generation of random arithmetic correlations from plain LWE}
}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\hyphenpenalty=10000\exhyphenpenalty=10000\relax\@title\par}
    \vskip 1.05em
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vskip .55em
    \@date\par
  \end{center}
  \vskip .4em}
\makeatother
\title{\texorpdfstring{T\kern0.04em w}{Tw}o-Message Post-Quantum Maliciously Secure Silent Random OLE and Beaver \texorpdfstring{T\kern0.04em r}{Tr}iples over Exponential Residue Rings from Plain LWE}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-01}

\begin{document}
\maketitle

\begin{abstract}
\noindent We construct a pseudorandom correlation generator for random oblivious linear
evaluation and additive Beaver triples over $\mathbb Z/P\mathbb Z$ for any prime or
composite $P\ge2$ of polynomial residue width $b=\lceil\log_2 P\rceil$. Two classical
messages after a fresh local common reference string suffice for a prescribed batch of
$N$ coordinatewise products. An encrypted right bit selects a left ciphertext. The second
speaker proves that the masks in the reply agree with those in an encrypted test whose
output the first speaker recomputes. The product equations hold on every honest tape,
including sampling fallbacks.

Under plain decisional learning with errors at a polynomial modulus, we prove straight-line
standalone simulation with abort and programmable completion for either single static
malicious corruption. The quantum assumption covers polynomial-time quantum adversaries
with classical messages. For an externally agreed $P$, communication including the
reference string and both proofs, and the combined key length, are polynomial in
$n+\log(N+1)+\log(b+1)$ for internal dimension $n$. Expansion is local. With a public
reference string, independent tapes and no private setup, one message cannot give perfect
correctness and both corruption guarantees when $N\log P$ grows without bound.
\end{abstract}

\section{Introduction}\label{sec:intro}

A Beaver triple~\cite{beaver} lets two parties prepare for multiplication before they
know their inputs. For additive shares, each party can multiply its own shares locally.
The two cross products remain. In random oblivious linear evaluation (OLE), each party
gets a random vector and a share of its coordinatewise product with the other vector.
Two such instances supply the cross products. Can the second speaker finish both products
and prove that it used the same masks in the computation and in the reply, without
waiting for a further message?

A pseudorandom correlation generator (PCG) separates a short setup exchange from
\emph{silent} local expansion. Boyle et al.~\cite{bcgik19,bcgikrs19} developed this
approach, including two-message malicious protocols for related correlations. Their
Ring-LPN construction~\cite{ring} already gives malicious OLE with the completion rule
below. Abram et al.~\cite{ados22} give active silent preprocessing. Here we combine
two messages, exact products over arbitrary residue rings and a proof of consistency
under the same plain learning with errors (LWE) assumption as the generator.

Fix a batch size $N\ge1$ and $R=\mathbb Z/P\mathbb Z$, with $P\ge2$.
Write $\odot$ for coordinatewise multiplication. Before setup the parties agree on the
integer $P$. They use it throughout the session, including local expansion. Its residue
width is $b=\lceil\log_2 P\rceil$. Only $b$ enters the short proofs. For example,
$P=5,6,8$ give the same width, but the chunk 7 reduces to $2,1,7$, respectively.

\paragraph{Scope.} Messages travel over authenticated classical channels. Each execution
uses a fresh, honestly generated, structured public common reference string (CRS).
Neither party has private setup information. We prove standalone security with abort
for one static malicious corruption. We make no claim of universal composability (UC),
global or reusable setup, adaptive corruption, fairness or chosen-input OLE.

\subsection{Main result}

Throughout Theorem~\ref{thm:main}, the external security parameter $\lambda$ and the
internal LWE dimension $n\ge2$ are polynomially bounded in each other. Both $N$ and $b$
are polynomially bounded in $n$. The default is $n=\lambda$. Section~\ref{sec:cost}
gives a second choice for growing output families. The session fixes $P$ externally.
We count both single-use noninteractive zero-knowledge (NIZK) proofs.

\begin{theorem}[Two-message silent generation]\label{thm:main}
Assume decisional plain LWE for polynomially many samples with the polynomial power-of-two
modulus and error law in Section~\ref{sec:parameters}. There is a two-message protocol,
party 0 speaking first, for short keys of a random vector-vector OLE pseudorandom
correlation generator. Its deterministic local maps give
\[
(x,z_0),\quad (y,z_1),\qquad z_0+z_1=x\odot y \quad\text{in }R^N.
\]

Two parallel lanes in the same messages give keys for additive shares of Beaver triples,
\[
  (a_0,b_0,c_0),\quad (a_1,b_1,c_1),\qquad
  c_0+c_1=(a_0+a_1)\odot(b_0+b_1).
\]
Both equations hold on \emph{every} honest tape, including all setup tapes and
sampling fallbacks. The protocol has straight-line standalone simulation with abort for one
static malicious corruption, as defined below. The result applies to polynomial-time quantum
adversaries with classical messages under the corresponding quantum decisional LWE
assumption. All algorithms of the honest parties are classical.

With internal dimension $n$, the total number of transmitted bits including the entire fresh
CRS and the two NIZK proofs, and the joint length of the saved keys, are bounded by a
fixed polynomial in
\[
n+\log(N+1)+\log(b+1).
\]

Public parameters can be supplied separately or charged an extra $O(b+\log(N+1)+\log(n+1))$
bits. Each side uses $O(N\,\mathrm{poly}(n,b,\log(N+1)))$ bit operations for setup and for
expansion. A single coordinate can also be expanded in $\mathrm{poly}(n,b,\log(N+1))$
operations. Section~\ref{sec:cost} specifies the growing-batch limit for $o(N\log P)$,
including an optional choice of $n$ for any polynomially growing output length. There is no
factor polynomial in the \emph{value} of $P$.
\end{theorem}

\paragraph{Interpreting the theorem.} Zero error concerns the two product equations.
The distributions are computationally indistinguishable from the ideal ones. Both
setup and expansion scan the batch. The conservative exponent $c_*=40$ in
\eqref{eq:length} gives an asymptotic saving in the regimes of Section~\ref{sec:cost}.

\subsection{What the ideal experiment supplies}

We use the reverse-sampling definition~\cite[Def.~12]{bcgik19} and the protocol
interface~\cite[Defs.~5--6]{bcgikrs19} of Boyle et al. Their corruptible OLE
functionality~\cite[Fig.~9, p.~41]{ring} fixes the corrupt pair before drawing
the opposite operand. We use this order over the agreed ring $R$. Uniform draws below
are exact, and every vector belongs to $R^N$.

\begin{samepage}
\begin{itemize}
\item With both parties honest, draw independent uniform $X,Y,Z_0$ and set $Z_1=X\odot
Y-Z_0$.
\item With party 0 corrupt, the simulator may abort or supply $(x_*,z_{0*})$. Only then draw
fresh uniform $Y$ and give party 1 $(Y,x_*\odot Y-z_{0*})$.
\item With party 1 corrupt, exchange the roles. After $(y_*,z_{1*})$ is fixed, party 0 gets
$(X,X\odot y_*-z_{1*})$ for fresh uniform $X$.
\item For triples, with no corruption sample $a_0,b_0,a_1,b_1,c_0$ independently uniformly
and set $c_1=(a_0+a_1)\odot(b_0+b_1)-c_0$. For one corruption, fix its three shares or
abort, then sample the other two operand shares independently uniformly and complete the
remaining product share.
\end{itemize}
\end{samepage}

Translation in the additive group gives these conditional laws even for composite $P$.
Abort delivers $\bot$ to the honest party. The simulator supplies the session CRS,
never learns the fresh completion and has no veto after programming.

For each party fixed as corrupt before setup and each efficient malicious adversary
there is an efficient straight-line simulator such that every efficient final test has
negligibly different acceptance probabilities in the real and ideal experiments. The test
sees the adversary's full final state jointly with the honest expanded output or $\bot$.
The state includes auxiliary input, transcript and any retained keys, tapes, intermediate
computations or quantum state. The adversary may discard its output. We allow nonuniform
algorithms and independent auxiliary advice as in Section~\ref{sec:parameters}. With
no corruption we compare the simulated public view jointly with \emph{both} ideal
outputs to the real transcript and outputs.

The generator fixes a batch size in advance. It does not require a corrupt party to explain
an independently prescribed uniform long output by a short seed. Section~\ref{sec:forced}
gives a counting obstruction to that stronger requirement. Section~\ref{sec:lower} proves
message optimality for the present interface.

\subsection{The construction in brief}

An encrypted left bit is already a column $X$ at a small scale $L$. To multiply by a right
bit, decode the right bit \emph{homomorphically} into a choice between $0$ and a padded copy
of $X$. The choice table runs under the concatenation of two secrets. Party 0 sends a public
key for its part. Party 1 can build the entire table control array using this key and its
own fresh secret, without knowing the left bit or its phase. This asymmetric last operation
is why no exchange of both owners' terminal-secret bits is needed.

A mask applied to each resulting column must avoid both a rounding cut and the ends of a
label interval. Party 1 checks all columns locally. It proves consistency of short data and
one decryption, while party 0 recomputes the encrypted test. To hide the right operand,
split it additively. On the first summand with a suitable shifted mask, one can remove the
right secret from the transmitted mask by an exact change of variables. The probability of
that event stays inside the distinguishing experiment.

In the four-round construction of Peng and Wu~\cite{pwextension}, each owner needs
oblivious transfers (OTs) for its old secret bits. Here the right speaker alone supplies
the final controls, eliminating the reverse transfers. Both single-use NIZKs use
the generator's modulus $q=2^k$.
Section~\ref{sec:nizk} constructs the proofs, Section~\ref{sec:protocol} specifies the
messages, and Sections~\ref{sec:security}--\ref{sec:cost} prove security and the resource
bounds.

\section{Parameters, finite sampling and expansion}\label{sec:parameters}

All logarithms below are binary. Write $\mathbb Z_q=\mathbb Z/q\mathbb Z$. Use least
significant bit first in every fixed-width word, canonical residues and a fixed order of
coordinates, rows and gates. All sampling tapes are fresh and mutually independent unless a
reuse is specified. Let $n\ge 2$, $r=n$, $w=b+n$, $M=Nw^2$, and
\[
B=2^{\lceil\log(256M)\rceil}.
\]
For a candidate bit width $k$ put
\[
\begin{aligned}
 q&=2^k,\quad L=q/B,\quad \nu=nk,\quad d=n+1,\quad D=dk,\\
 d_\times&=2n+1,\quad D_\times=d_\times k,\quad m=D+4n,\\
 E_0&=\nu D n^2,\qquad E=E_0+\nu D_\times(m+1)n^2 .
\end{aligned}
\]
Let $c=\lceil\log(2n^2+1)\rceil$. Take the first $k\ge\max(4c+8,\log B+4)$ satisfying
\begin{equation}\label{eq:modulus}
q>\max\{32E,\ 128MB(4E+1),\ 8mn^2,\ 4(DE_0+n^2)\}.
\end{equation}
The right side is polynomial in $n,N,b,k$ with absolute degrees. Hence
$k=O(\log(n(N+1)(b+1)))$, and $q$ is polynomial in $n$ whenever $N,b$ are. In particular $L$
is an even integer. The parameters ensure enough space for the guard and the last inequality
will also give perfect exclusion of a bad proof challenge. No circuit loops over $q$, $B$ or
$P$.

\paragraph{Assumption.} For uniform $s\in\mathbb Z_q^n$, independent rows
\[
\begin{gathered}
  (a,-a^\top s+e),\qquad a\ \text{uniform in }\mathbb Z_q^n,\\
  \Pr[e=t]\ \propto\ \exp(-t^2/(2n^2)),\quad t\in\mathbb Z
\end{gathered}
\]
are indistinguishable from independent uniform rows. Use this assumption for the indicated
polynomial parameters, polynomial sample counts and nonuniform distinguishers, quantum if
the adversary is quantum, with the same independent auxiliary advice convention. The sign of
a uniform secret is immaterial. Reductions for different independent secrets are by hybrids.
No structured ring samples, circular security, random oracle, or auxiliary proof assumption
is used.

\paragraph{Bounded tape sampler.} Restrict to $|t|\le n^2$, approximate each weight by the
reciprocal of $\sum_{j=0}^{16n^2}(t^2/(2n^2))^j/j!$, normalize, and round cumulative
endpoints down on the grid of denominator $2^{4n}$. Use a uniform $4n$-bit word and
half-open intervals. These rationals and the endpoint table have polynomial bit complexity.
The tail beyond $n^2$ is $O(\exp(-n^2/2))$ by a geometric bound. For $0\le z\le n^2/2$, the
omitted positive exponential series after $J=16n^2$ is at most $2(\mathrm e z/(J+1))^{J+1}$,
by the ratio bound and the factorial inequality. This also bounds the relative reciprocal
error. The grid costs at most $(2n^2+1)2^{-4n}$ in variation. The total change for
polynomially many rows is negligible. Every tape, even an adversarial one, produces a
bounded error. Hereafter all actual samples use this rule.

\subsection{A generator with polynomial work per tree level}

For clarity we give a plain-LWE implementation, including the cost of generating errors. For
a uniform $t$-bit word $Z$, a function $V(Z)$ of range size at most $J$, and an independent
universal hash seed $h$ with collision probability at most $2^{-\ell}$ on unequal inputs,
the distance of $(h,V,h(Z))$ from $(h,V,U_\ell)$ is at most $\frac12\sqrt{2^\ell J/2^t}$.
Indeed on a fiber of size $u$ the mean collision probability is at most $2^{-\ell}+1/u$.
Subtract $2^{-\ell}$, use Cauchy--Schwarz for variation and then average using $\mathbb
E[1/u]\le J/2^t$.

Set $m_0=2n$, $t=4nm_0$, $f=t-m_0c-2n$, and
\[
a=(m_0 n+n)k+t+(t+f-1).
\]

A uniform $a$-bit input parses as a uniform $m_0\times n$ matrix $H$ over $\mathbb Z_q$, a
secret $s$, an error tape $Z$ of $t$ bits, and a binary Toeplitz seed $h$ of $t+f-1$ bits.
Output in order
\[
(H,-Hs+e(Z),h,F_hZ),\qquad (F_h)_{ij}=h_{i-j}
\]
where the hash is binary with $f$ rows, and diagonals run from $1-t$ to $f-1$. For a nonzero
tape difference its first nonzero index supplies a fresh diagonal in each consecutive output
row. Thus collision probability is $2^{-f}$. With $V=e(Z)$, $J\le 2^{m_0c}$, replace the
hash by independent uniform at cost at most $2^{-n-1}$, then replace the LWE rows by
uniform. This step gains $g=n(k-2c-2)\ge nk/2$ bits.

Iterate $\lceil a/g\rceil$ steps, always taking the first $a$ output bits as the next state
and saving the remaining $g$ bits. The last state and the first $a$ saved bits are the two
children. Starting from a seed $\rho$, double level by level until the leaf strings cover
$\ell$ bits, then take their left-to-right prefix $G_\ell(\rho)$. A short prefix can be
taken from the seed itself. Replace steps in time order and nodes from the root down. The
input of each replaced step is then uniform and independent of the retained earlier output.
This proves pseudorandomness for every polynomial length. In particular define
\[
U(\rho)_j=\sum_{h=0}^{w-1} 2^h G_{Nw}(\rho)_{j,h}\pmod P,\qquad 1\le j\le N .
\]
Reducing uniform chunks costs at most $NP/2^w\le N2^{-n}$ in variation. The relation of the
outputs will be exact even for biased chunks.

A doubler is a fixed polynomial-size, polynomial-depth Boolean circuit in $n,k$. The sampler
uses comparisons with its public table. Use NAND, copy and public constants, with copies to
equalize depths. For $G_\ell$ a full level runs in parallel. The depth is
$\mathrm{poly}(n,k)(1+\lceil\log(\ell+1)\rceil)$ and size
$O((1+\ell)\mathrm{poly}(n,k,\log(\ell+1)))$. A path to a leaf uses only the indicated child
at each node. The depth is obtained by counting levels and using the one-doubler depth. The
generator circuits need not be unrolled to create their encrypted descriptions.

\subsection{\texorpdfstring{T\kern0.04em w}{Tw}o elementary public-key facts}

An ordinary public key is $K=[H\mid p]$ with $m$ LWE rows, $p=-Hs+e$. A bit $v$ is encrypted
with fresh $u\in\{0,1\}^m$ by
\begin{equation}\label{eq:encrypt}
K^\top u + v(q/2)e_d \pmod q.
\end{equation}
Here $e_j$ denotes a unit vector when subscripted by a coordinate. Decode by the nearer of
$0,q/2$ in circular distance of the phase under $(s,1)$, with ties to zero. The error is at
most $mn^2<q/8$ for \emph{all} binary coins. Strings use independent coins per bit.

For uniform $A\in\mathbb Z_q^{m\times j}$ define $\delta(A)=\mathrm{TV}(A^\top
u,\mathrm{Unif}(\mathbb Z_q^j))$ with $A$ fixed. A difference of distinct binary inputs has
a unit entry $\pm1$. The same hashing argument gives
\begin{equation}\label{eq:leftover}
\mathbb E_A\delta(A)\le\tfrac12 2^{(jk-m)/2}.
\end{equation}
This applies to $j=d$ and $j=n$. For fixed $A$, translations preserve the bound, and
independent coins for $l$ columns cost at most $l\delta(A)$. LWE followed by
\eqref{eq:leftover} proves privacy under chosen-plaintext attack (CPA) for
polynomial-length strings encrypted by~\eqref{eq:encrypt},
including adaptive messages. The estimate for $j=n$ will apply even when the column $p$
paired with the uniform $H$ was chosen maliciously.

\section{Encrypted selection with a column as payload}\label{sec:selection}

We use two scales for encrypted bits. The public-key ciphertext in~\eqref{eq:encrypt}
encodes one at $q/2$. A wire in the computation below encodes one at $q/4$. We write
$G_{d'}$ without a seed argument for the gadget matrix, and $G_\ell(\rho)$ for the generator
of Section~\ref{sec:parameters}.

For a secret of length $d'-1$, a column $C\in\mathbb Z_q^{d'}$ has phase $\phi(C)=(s,1)^\top
C$. Let $G_{d'}$ have columns $2^j e_i$ in coordinate and bit order, $0\le j<k$. Use
$\operatorname{bin}(C)$ for its $d'k$ canonical bits, so $G_{d'}\operatorname{bin}(C)=C$.
Ordinary encrypted bits have phase $v q/4$ plus a small error.

We use the gadget decomposition of Gentry, Sahai and Waters~\cite{gsw} to implement
a selection by an external product. For a bit $\beta$ under a new secret, set
\begin{equation}\label{eq:select}
M_\beta=Z+\beta G_{d'}, \qquad
\operatorname{Sel}_\beta(C,C')=C+M_\beta\operatorname{bin}(C'-C)
\pmod q .
\end{equation}
If every column of $Z$ has phase of absolute centered size at most $e_{\max}$, the result
has the phase of the selected column plus error at most $d'k e_{\max}$. This is an identity
with a bounded subset sum. The selected column need not contain a bit or even a known
plaintext. At each step only \emph{one} prior error is inherited.

\subsection{Refreshing a wire}

The refresh builds on encrypted permutations~\cite{asp} and homomorphic
accumulators~\cite{dm}.
Here the accumulator is an explicit table of columns. Within an ordinary encrypted
description use independent uniform $n$-word secrets at input
and at each successive layer. An input bit is a fresh transposed LWE row shifted by
$v(q/4)e_d$. For every bit of the preceding secret publish a control \eqref{eq:select} with
$D$ fresh independent transposed LWE rows under the new secret. One set of controls works
for every wire in the layer.

To evaluate NAND take the sum $C$ of its two old columns. For a copy use a single column.
Their old phase is a multiple $i q/4$ with $i\in\{0,1,2\}$ plus error bounded by $2E_0$.
Write it as $z_0+\sum_{\ell=1}^{\nu}\beta_\ell z_\ell$, where $z_0=C_d$ and $z_\ell=2^jC_i$
for the appropriate old secret coordinate and bit. Compute
\[
Q=8(\nu+1),\qquad h_\ell=\lfloor Qz_\ell/q+1/2\rfloor\bmod Q
\quad(0\le\ell\le\nu).
\]
The distance modulo one from $(h_0+\sum\beta_\ell h_\ell)/Q$ to the intended quarter is at
most
\begin{equation}\label{eq:quarter}
(\nu+1)/(2Q)+2E_0/q < 1/8.
\end{equation}
For each $u\in\mathbb Z_Q$ the nearest quarter is $\lfloor 4u/Q+1/2\rfloor\bmod 4$.
Initialize a table of columns with the desired output for this quarter. NAND is one on
quarters 0 and 1, copy is one on quarter 1, and unused quarters can give zero. Use the
public column $v(q/4)e_d$ for an ordinary result. For each $\ell$ update all positions
simultaneously by
\[
V^{(\ell)}_u=\operatorname{Sel}_{\beta_\ell}
     (V^{(\ell-1)}_u,V^{(\ell-1)}_{u+h_\ell}).
\]
Return $V^{(\nu)}_{h_0}$. The selected initial entry is indexed by $h_0+\sum\beta_\ell
h_\ell$. Equation~\eqref{eq:quarter} makes its quarter exact, and \eqref{eq:select} bounds
the new error by $\nu Dn^2=E_0$. Induction from the input rows proves correctness for
arbitrary polynomial depth. Ordinary decryption returns one exactly when the circular
distance to $q/4$ is strictly smaller than that to zero. Both ties, $q/8$ and $5q/8$,
give zero, even on a freely supplied column $c_T$. At the public-key scale the ties
$q/4,3q/4$ likewise give zero. Index and nearest-quarter rounding above, and label
rounding in Section~\ref{sec:masks}, round ties upward.

\paragraph{Export.} In a final copy layer initialize the table with column $W$ on quarter 1
and zero elsewhere. The resulting phase under the new secret equals $v\phi(W)$ up to the
selection error. We will use three payloads, a multiple of $e_d$, a gadget column, and an
encrypted left bit. Equation~\eqref{eq:quarter} is applied to the \emph{selector input}
only. There is no quarter decoding of the payload.

\paragraph{Description and hiding.} Denote a bundle for $l$ private input bits and $h$
layers by $\mathcal B(l,h)$. It comprises the input encryptions and the layer controls,
occupying
\begin{equation}\label{eq:bundle}
lD+h\nu D^2\ \text{bits}.
\end{equation}

Public circuit constants need no encryption. Identical layer counts can be obtained by
padding with copies. Evaluation is a deterministic public function even on arbitrary strings
of the right lengths. For honest generation these arrays are pseudorandom even with the
plaintext and auxiliary data generated independently of the secret and encryption coins.
Replace controls from last layer to first. For each layer the preceding secret is known to
the reduction and supplies the additive gadget shifts. Later uses of the new secret have
already disappeared. Finally replace the input rows with their known shifts. Each step uses
ordinary LWE. The same proof works if extra honest LWE rows under the terminal secret are
replaced \emph{jointly} with its last controls. In particular their uniform tops may be
taken from the challenge and supplied as part of the CRS.

\section{The two-key product column}\label{sec:product}

Party 0 has a seed $\rho$ and a bundle $\mathcal C$ computing $G_{Nw}(\rho)$ with a final
export of $L e_d$. Write $s$ for its last secret. For position $(j,h)$ the public result
$X_{jh}=(X_{\rm top},X_d)$ satisfies
\[
(s,1)^\top X_{jh}=L u_{jh}+e_x\bmod q,\qquad
|e_x|\le E_0,\qquad u=G_{Nw}(\rho).
\]

A uniform $H\in\mathbb Z_q^{m\times n}$ is in the CRS. Party 0 sends $p=-Hs+e$ for the
\emph{same} $s$ with fresh bounded errors, along with $\mathcal C$. There is one such pair
per OLE lane. Using this same secret lets the last table carry $X_{jh}$ without
introducing a mismatch in its phase.

Multi-key TFHE~\cite{mktfhe} uses external products to combine ciphertexts under
different keys. Here the order of the inputs matters. Party 1 knows every secret bit
that indexes the last table, so the nonzero payload can be the padded left ciphertext
itself. The left public block suffices for party 1 to construct every control.

For each $1\le i\le r$, party 1 uses independent $\lambda_i$, an ordinary bundle $\mathcal
D_i$ computing $v_i=G_{Nw}(\lambda_i)$ at ordinary scale, and a fresh independent secret
$t_i\in\mathbb Z_q^n$. Write $\beta_\ell$ for the bits of the terminal secret of $\mathcal
D_i$. They are known to party 1. Under the concatenated secret $(s,t_i,1)$ party 1 makes a
control for each such bit. For every column $g$ of $G_{d_\times}$ sample fresh
$u'\in\{0,1\}^m$, $a'\in\mathbb Z_q^n$ and bounded $e'$ and send the column
\begin{equation}\label{eq:control}
\begin{pmatrix}
       H^\top u'\\ a'\\ p^\top u'-(a')^\top t_i+e'
\end{pmatrix}+\beta_\ell g \pmod q .
\end{equation}
Let $\mathcal M_i$ denote all these controls. This costs $\nu D_\times^2$ bits per summand.
The phase before the gadget shift is $e^\top u'+e'$, at most $(m+1)n^2$ in absolute value.
There is no multiplication between the two secrets.

For every $(i,j,h,h')$, use the ordinary right output for $(i,j,h')$ as the selector input
of the final copy table of Section~\ref{sec:selection} with controls $\mathcal M_i$. Use
payload
\[
W=(X_{\rm top},0^n,X_d).
\]
Append a final coordinate 1 to the result to get $Y_{ijhh'}\in\mathcal T=\mathbb
Z_q^{2n+2}$. All columns are computable locally from the public descriptions. Put
\[
S_L=(s,0^n,0,0),\quad S_{Ri}=(0^n,t_i,1,0),\quad S_i=S_L+S_{Ri}.
\]
The left phase is carried through only when the right bit equals one.
Equations~\eqref{eq:select}--\eqref{eq:control} give, simultaneously on every valid tape,
\begin{equation}\label{eq:product}
S_i^\top Y_{ijhh'}= L u_{jh}v_{ijh'}+e_{ijhh'}\pmod q,
       \qquad |e_{ijhh'}|\le E .
\end{equation}
There are $M$ such columns per summand. No private party evaluates a gate that needs the
other party's coins. In particular the final control layer uses just the right terminal
bits. Neither $s$ nor $t_i$ is encrypted back under an earlier secret.

\subsection{Hiding one array from a malicious first speaker}

This fact will be used only after removing other uses of $t_i$ and the coins in
\eqref{eq:control}. The reduction knows the private right terminal bits. It can keep the
entire first-speaker state, with $p$ chosen after $H$ is seen. Replace the fresh pairs
$(a',-(a')^\top t_i+e')$ of the target array by uniform via LWE for secret $t_i$. The
independent uniform bottom hides $p^\top u'$ exactly for any $p$ and any $u'$. The last $n$
top words are also uniform. The only distribution left to change is $H^\top u'$ in the first
$n$ words, with a known translation. For fixed $H$ this costs at most $\nu
D_\times\delta(H)$ by \eqref{eq:leftover}. Averaging over the real CRS gives at most
\begin{equation}\label{eq:top}
\tfrac12\nu D_\times 2^{(nk-m)/2}.
\end{equation}

Even an acceptance indicator selected after observing $H$ can only decrease this average
upper bound. We never condition on acceptance. Thus the entire target control array can be
replaced by independent uniform data. This step explains why $H$ comes from the CRS. It also
explains why the public column $p$ needs a consistency proof for correctness but no
distribution test for privacy.

\section{Nonwrapping integer masks and the keys}\label{sec:masks}

For the canonical representative of $z\in\mathbb Z_q$ write
\[
R_B(z)=\lfloor(z+L/2)/L\rfloor\bmod B\in\{0,\ldots,B-1\},
\qquad d_c(z)=|(z\bmod L)-L/2|.
\]
This is nearest-center rounding with ties upward, and distance to the nearest cut. Apply the
following conditions to \emph{all} $M$ columns of a given $i$, writing $z=(D')^\top
Y_{ijhh'}\bmod q$ for the tested mask $D'$.

\begin{center}
\normalsize
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Set} & \textbf{Allowed labels} & \textbf{Cut distance} \\
\midrule
$\mathcal G_i$ & $1,\ldots,B-1$ & $d_c(z)>E$ \\
$\mathcal H_i$ & $1,\ldots,B-2$ & $d_c(z)>2E$ \\
\bottomrule
\end{tabular}
\end{center}

For a uniform $D'\in\mathcal T$ every single phase is uniform because of the appended 1.
This holds even on dummy descriptions. A union bound, with no independence requirement
between columns, gives
\begin{equation}\label{eq:maskprob}
\Pr[D'\notin\mathcal H_i]\le \epsilon=2M/B+M(4E+1)/L<1/64.
\end{equation}
The mask $T_{\rm f}=(0^{2n+1},L)$ always passes both tests. In the honest generation, party
1 draws independent uniform trials $U_i'\in\mathcal T$ after generating the descriptions,
and sets
\begin{equation}\label{eq:shift}
T_i=\begin{cases} U_i'& U_i'\in\mathcal G_i,\\ T_{\rm f}&\text{otherwise},\end{cases}
\qquad J_i=T_i-S_{Ri},\qquad A_i=J_i-S_L=T_i-S_i.
\end{equation}
Only $J_i$ is sent in the clear. There is one trial per summand and no rejection transcript.

\paragraph{Integer lift.} The examples in Section~\ref{sec:limits} separate two failures.
At label zero a noiseless subtraction can wrap to label 7. At phase 23 an allowed error
can reach the cut at 24. The lower endpoint and the strict cut distance exclude these
two cases. If $T_i\in\mathcal G_i$, subtracting $S_i$ decreases the center by zero or one step, with
offset change at most $E$ by \eqref{eq:product}. It crosses no unintended cut and the old
label is at least one. Hence
\begin{equation}\label{eq:lift}
R_B(T_i^\top Y_{ijhh'})-R_B(A_i^\top Y_{ijhh'})
                       =u_{jh}v_{ijh'}\qquad\text{in }\mathbb Z .
\end{equation}

Conversely $A\in\mathcal H_i$ implies $A+S_i\in\mathcal G_i$ on genuine arrays. A step
upward raises a label of at most $B-2$ by at most one and leaves cut distance greater than
$E$. These statements allow negative errors, ties away from the admitted sets and arbitrary
zero divisors in $R$.

For an array $D'=(D'_i)$ let
\[
F(D')_j=\sum_{i=1}^r\sum_{h,h'=0}^{w-1}2^{h+h'}R_B((D'_i)^\top Y_{ijhh'})\pmod P.
\]
Let $\sigma$ be a fresh independent $a$-bit seed sampled by party 1. Both keys contain
$\sigma$ and the public descriptions needed to regenerate the $Y$'s. In addition party 0
keeps $\rho,A$ and party 1 keeps $(\lambda_i)_i,T$. The deterministic maps give
\begin{equation}\label{eq:maps}
\begin{array}{ll}
x=U(\rho), & z_0=-U(\sigma)-F(A),\\
y=\sum_{i=1}^r U(\lambda_i), & z_1=U(\sigma)+F(T).
\end{array}
\end{equation}
Equation~\eqref{eq:lift} gives $z_0+z_1=x\odot y$ by the distributive law on the unreduced
binary chunks, followed by reduction modulo $P$. Only the individual bit products enter the
noisy phase. Neither a whole operand nor its product has to fit in $\mathbb Z_q$.

\paragraph{Exposing one key.} An honest central generator samples the choices in
Sections~\ref{sec:product}--\ref{sec:masks}, including a uniform $H$. Setup distributes
exactly these keys. In a passive run each simulator in Section~\ref{sec:security}
decrypts a genuine witness ciphertext to its unique plaintext. For party 0 the genuine
reply gives $(T-S)_i=J_i-S_L=A_i$. For party 1 the extracted right seeds, $T,\sigma$
and the public columns determine its output. Thus in either run the programmed pair is
precisely the expansion~\eqref{eq:maps} of the retained key. Projecting that joint
comparison to the key and opposite completion proves exposed-key security. The same
identification holds lane by lane before triple recombination. Separately, forgetting
the transcript in Section~\ref{sec:public} gives joint output pseudorandomness.

\section{Extractable NIZK proofs from plain LWE}\label{sec:nizk}

The second speaker must prove that the transmitted shifts and the encrypted test use
the same masks and that the last column decrypts to one. The first speaker can repeat
the long public evaluation outside this proof. Section~\ref{sec:limits} lists the
three checks and their roles. We need two independent, single-use CRS proofs.
We give a self-contained construction at the same modulus $q=2^k$,
including perfect completeness, adaptive zero knowledge and the
argument for quantum distinguishers. It uses the bad-challenge idea of Canetti et
al.~\cite{canetti19} and the LWE exclusion argument of Peikert and
Shiehian~\cite[Sections~3--5, Thm.~5.4 and Rem.~5.5]{ps19}. The evaluator of Section~\ref{sec:selection} exports
gadget columns directly. A masked truth table supplies a two-challenge test for the given
circuit. We use no succinct proof theorem.

\subsection{A public hash avoiding a prescribed function}\label{sec:hash}

For any fixed polynomial-size Boolean computation $f_\theta(z)$ with secret parameter bits
$\theta$, public input $z$ of fixed length and $D$ output bits, create an ordinary bundle on
$\theta$ for this computation. Public input bits are constant columns supplied at evaluation
time. Include one extra export layer. On output bit $j$, export gadget column $g_j$ of $G_d$
as payload, giving a public column $C_j(z)$. Under the final secret $s_f$, its phase differs
from $f_\theta(z)_j\phi(g_j)$ by at most $E_0$. Publish also an independent row under $s_f$
shifted by $(q/2)e_d$, transposed as $C_*$. The hash key consists of the bundle and $C_*$.
Define
\[
\mathsf{Hash}(z)=\operatorname{bin}\left(C_*+\sum_{j=1}^D C_j(z)\right).
\]
If this equals $f_\theta(z)$ then multiplying by $G_d$ and taking the phase gives
$0=q/2+e_*+\sum_j e_j\bmod q$. This is impossible by \eqref{eq:modulus}, since
$|e_*|+\sum_j|e_j|\le n^2+DE_0$. This argument holds for \emph{every} input on each setup
tape.

The row $C_*$ shares the final-layer secret $s_f$ with the derived control array of the
export layer. Only the row coins are fresh. In a
\emph{single joint LWE replacement}, take the row for $C_*$ and every row underlying the
final controls from one challenge under $s_f$. The reduction knows the preceding secret, so
it can add the gadget shifts and the fixed shift $(q/2)e_d$. It then replaces the earlier
layers in reverse order as in Section~\ref{sec:selection}. Thus the hash key is
indistinguishable from uniform even given $\theta$ and data generated with it, provided the
bundle coins and $s_f$ are fresh. The hash is total in either mode.

\subsection{The proof for a circuit}\label{sec:circuit}

Fix a public circuit for $\mathcal R(X,Z)$, with fixed statement and witness widths. Draw a
uniform $2a$-bit string $\tau$ and use the augmented relation
\begin{equation}\label{eq:augmented}
\mathcal R(X,Z)=1\quad\lor\quad G_{2a}(\xi)=\tau.
\end{equation}
Use a fixed NAND circuit with a distinct final output gate, public input wires for $X,\tau$
and constants, and private input wires for $Z,\xi$. Fill unused private inputs with zeros.
Generate a fresh commitment key $K_c$ as in \eqref{eq:encrypt}, retaining its secret
$\theta$ just for the hash setup. A commitment to one bit is \eqref{eq:encrypt}, opened by
the bit and the binary coins. It has a unique possible opened bit on every genuine key by
exact decryption.

In each of $D$ independent repetitions, independently mask every wire by a uniform bit
$m_v$, except $m_{\mathrm{out}}=0$. Commit separately to these masks and the following bits
with fresh coins.

\begin{itemize}
\item For every public input wire $v$, commit to its bit XOR $m_v$.
\item For a gate $v=\mathrm{NAND}(i,j)$, commit to all four entries
\[
  B_v(l,l')=\mathrm{NAND}(l\oplus m_i,l'\oplus m_j)\oplus m_v.
\]
\end{itemize}

There is no table for a private input wire. The total commitment list over the repetitions
is $C$. Define the challenge string as $\mathsf{Hash}(X,\tau,C)$. For each repetition answer
the corresponding bit of this challenge.

\begin{description}
\item[Challenge 0.] Open all commitments and verify every opening. Explicitly check
$m_{\mathrm{out}}=0$, the other mask conventions, all public input entries and all
truth tables using the opened masks.
\item[Challenge 1.] Send a bit $l_v$ for each wire. Open just the public input entries
and the cell indexed by
$(l_i,l_j)$ in each gate. Check each opening against its commitment and the label $l_v$ of
that wire, and require $l_{\rm out}=1$. The prover uses the actual wire value XOR $m_v$. No
mask commitment is opened in this branch.
\end{description}

In each repetition allocate one $(m+1)$-bit slot per commitment, in list order, and
one label bit per wire. An opening slot holds the bit followed by its $m$ coins.
In challenge 0 all openings are present and every label position is zero. In challenge 1
only the indicated openings are present. Fill every unused slot with zeros and reject
nonzero padding. Padding is never interpreted as an opening. Both deterministic checks
accept every honest answer on a true instance.

For setup, choose the hash function of Section~\ref{sec:hash} for the following $f_\theta$.
Decrypt the commitment list with the secret of $K_c$ and, in each repetition, output 0 if
the decoded data pass the structural checks of challenge 0, and 1 otherwise. The structural
predicate explicitly checks the decoded output mask $m_{\mathrm{out}}=0$. It needs no
openings or hash key. Its circuit is fixed before generating the hash key. For a false
augmented statement, an accepting response to 0 forces the structural checks to pass. An
accepting response to 1 forces them to fail. Indeed if they passed, exact decryption of the
opened cells would let us unmask all labels, including private inputs, to obtain an
accepting assignment. In particular, the fixed mask makes an output label of one decode to a
true output. Thus accepting a false statement would require equality of the entire hash and
$f_\theta$, excluded by Section~\ref{sec:hash}. The real proof CRS contains
$(\tau,K_c,\text{hash key})$. Except with probability at most $2^{-a}$ over $\tau$, it is
simultaneously sound for every false original statement. This soundness includes statements
depending on the whole CRS.

\subsection{Adaptive zero knowledge}\label{sec:zk}

In the real proof experiment replace the hash key by uniform, using Section~\ref{sec:hash},
then replace $\tau$ by $G_{2a}(\xi_*)$ for uniform $\xi_*$, then replace $K_c$ by a uniform
matrix using LWE. In these changes keep proving with the original witness. Each replacement
permits the true statement and its witness to be selected after providing the resulting
reference string. Only public computation is needed after each replacement.

Fix the uniform-mode matrix $K_c$ and compare two true witnesses. Given the committed
bits, first sample the commitment columns and determine which entries to open. For
each opened entry independently draw its coins conditional on its bit and column under
$K_c$. On an empty fiber return $0^m$ for that entry alone. Never test for coins of an
unopened entry. This sampling order is exact on genuine commitments since the masks,
assignment and entire list $C$ determine the openings without further access to coins.
Replace all commitments by independent uniform columns in this experiment at cost at most
$l_c\delta(K_c)$ for $l_c$ committed bits. This bound holds for every assignment even if it
depends on $K_c$.

Now fix the uniform columns and resulting challenges. In a 0 repetition the full masked
tables and masks are independent of the witness. In a 1 repetition all nonoutput labels are
independent fair bits and the output label is one, since each nonoutput wire has its own
fresh mask. The opened positions and their bits are determined by these labels. Conditional
opening laws depend only on the opened bits, positions and fixed columns. The joint response
law is therefore identical for the two witnesses, also for challenges depending on all
repetitions. Returning to actual coins gives cost at most $2l_c\mathbb E\delta(K_c)$ by
\eqref{eq:leftover}. This comparison uses no efficient conditional sampler. The actual
simulator draws the uniform-mode arrays, keeps $\xi_*$ and uses the ordinary prover with the
second witness of \eqref{eq:augmented}. It can prove even changed statements in this mode.
It never needs a witness of the first disjunct.

This proves adaptive computational zero knowledge for a single use, with perfect
completeness in the real system. The argument consists of classical sample replacements and
statistical comparisons for each fixed classical input. An auxiliary quantum state can be
retained throughout. Conditioned on the classical statement and original witness, the honest
proof coins are fresh, and the statistical comparison also bounds the trace distance with
the retained state. All computational comparisons run the distinguisher forward once. This
is why no quantum rewinding or quantum random oracle theorem is needed.

\subsection{Straight-line extraction and size}\label{sec:extraction}

Give each message direction a fresh ordinary extraction key $K_e$ in addition to its
independent proof CRS. For the core relation $\mathcal R_i(X_i,Z_i)$ send a bitwise
encryption $I_i$ of $Z_i$ and prove, by the preceding system,
\begin{equation}\label{eq:extract}
\exists Z_i,u_i:\quad I_i=\operatorname{Enc}_{K_e}(Z_i;u_i)
                        \ \land\ \mathcal R_i(X_i,Z_i)=1.
\end{equation}

All coins $u_i$ must be binary. Real setup discards the decryption secrets. A simulator can
retain the relevant extraction secret and still give the real CRS. Outside the soundness
exception, a valid proof forces \eqref{eq:extract}, and every opening produces the same
$Z_i$ by \eqref{eq:encrypt}. Decrypt, parse and check $\mathcal R_i$ without recovering
$u_i$. On extraction failure the simulator programs abort, sends the fixed abort symbol
if a reply is due, and stops the exchange. In privacy hybrids first simulate
the honest proof on its true statement, then change $I_i$ to an encryption of zeros by CPA.
All further proof changes use the simulator's witness of \eqref{eq:augmented}. The
adversarial proof string is always verified with its own independent real CRS when
extracting.

For a size-$S$ augmented circuit including input wires, write $l_c\le6DS$ for the
number of commitments. Each takes $D$ bits plus its $(m+1)$-bit opening slot, used or
padded. Label slots take $O(DS)$ further bits. The structural computation uses
$O(DS)$ decryptions and local checks of polynomial cost in $n,k$. Its padded depth
$h_f$ is polynomial in $S,n,k$, even
using serial evaluation. The hash key has length $\nu D+(h_f+1)\nu D^2+D$, counting the
final export separately. Add the $2a$ bits of $\tau$, two ordinary keys of $mD$ bits and
$D|Z_i|$ bits for $I_i$. This is a non-succinct proof of a \emph{short} relation. The
commitment circuit has no reference to its own hash, and no proof is included inside another
proof circuit.

\section{The two messages}\label{sec:protocol}

\paragraph{Session and proof inputs.} Use one lane for OLE and the two ordered lanes
of Section~\ref{sec:triples} for triples. Honest lane coins are independent. Fix the
encodings, tape lengths, circuits and integer $P$ before setup. Let $H_{\rm lanes}$
list the independent uniform matrices $H$ in the session CRS. For each direction
$i=1,2$ the CRS also provides an independent $(\tau_i,K_{c,i},\text{hash key}_i)$
and extraction key $K_{e,i}$ as in Section~\ref{sec:extraction}. Real setup discards
all secrets.

Write $C_1,C_2$ for the ordered lists of cores below and
$\eta_i=(n,N,b,\text{role}_i,\text{lane count}$ $\text{and order})$, with widths derived
canonically. Each message carries one encryption $I_i$ of its joint witness and
one proof $\pi_i$ of the conjunction~\eqref{eq:extract}. The verifier constructs the
public inputs for the two directions in the following order.
\[
 (\eta_1,H_{\rm lanes},K_{e,1},C_1,I_1),\qquad
 (\eta_2,H_{\rm lanes},K_{e,2},C_1,C_2,I_2).
\]
In~\eqref{eq:extract}, $K_{e,i},I_i$ enter the encryption check and the remaining
fields form $X_i$ for $\mathcal R_i$. The verifier uses the session matrices and keys,
the direction's own proof CRS and, in the second check, party 0's actual first cores.
The hash key stays outside its defining circuit.
Neither relation takes a prior proof or a guard trace. The only ring parameter bound
by the proofs is $b$. The proofs cannot certify agreement on the integer $P$ across
equal-width sessions. Both parties, the simulator and the ideal experiment use the
same external $P$. In particular, $U$ and $F$ reduce modulo $P$ during local expansion.

Parse in the fixed order. Reject missing or extra fields, wrong widths, roles, tags or
lane order, nonbinary tape fields and noncanonical encodings or padding. Evaluation
is total even on dummy arrays of the prescribed widths.

\subsection{External guard evaluation}

Write $\mathcal P$ for the public data determining the columns in
Sections~\ref{sec:selection}--\ref{sec:product}. Let $C_{\mathcal P}(T)$ be the conjunction
of all tests $T_i\in\mathcal G_i$. A leaf uses one public column of $Y$ as constants and the
appropriate private mask words as inputs. Compute the dot product modulo $2^k$, slice the
low $\log L$ bits for the cut distance and use addition by $L/2$ modulo $q$ and a right
shift for the label. The leaf uses a fixed layout of size and depth $\mathrm{poly}(n,k)$
even when a public coefficient vanishes. Combine the $rM$ leaves by a balanced binary AND,
padding with true constants to a power of two. End with an ordinary copy. With
$t_T=r(2n+2)k$, use a bundle $\mathcal E=\mathcal B(t_T,h_T)$ where
\[
h_T=h_{\rm leaf}(n,k,\log L)+2\lceil\log(rM)\rceil+1
\]
for a fixed padded leaf depth. All leaves at the same level reuse the layer controls. In
particular no list of leaf constants or leaf ciphertexts is in the bundle. The final column
\begin{equation}\label{eq:guard}
c_T=\operatorname{Eval}(\mathcal E,C_{\mathcal P})
\end{equation}
has $D$ bits. The entire right side is a deterministic function of the public descriptions
and $\mathcal E$. The party generating the bundle knows the last secret $\kappa$.
Gentry~\cite[pp.~25--26]{gentry09} proposed checking an encrypted evaluation by proving
well-formedness and having the verifier recompute the output ciphertext. Gentry et
al.~\cite{gentry15} develop this approach further. Here the public recomputation covers all
guard leaves, while the reply proof binds the masks and a single final decryption.

\subsection{Message 1, party 0 to party 1}

Party 0 draws $\rho$ and creates $\mathcal C,s,p$ as in Section~\ref{sec:product}. Its core
per lane is $(\mathcal C,p)$. Witness $Z_1$ contains the seeds, bundle generation tapes and
the error tapes for $p$. Relation $\mathcal R_1$ regenerates the bundles, derives each $s$,
and checks $p=-Hs+e$ from exactly these data. Bundle generation encrypts the seed and
supplies the layer controls without evaluating the long tree. Send $(C_1,I_1,\pi_1)$.
Party 1 parses and verifies the joint proof. On a missing or invalid first message it
returns the fixed abort symbol and outputs $\bot$.

\subsection{Message 2, party 1 to party 0}

For each lane party 1 creates $(\lambda_i,\mathcal D_i,t_i,\mathcal M_i)_i$, computes all
columns, follows \eqref{eq:shift}, and creates $\sigma$ and
\[
c_\sigma=\operatorname{Enc}_{[H\mid p]}(\sigma).
\]

Generate a fresh guard bundle on $T$ and compute \eqref{eq:guard}. The reply core is
\[
\big((\mathcal D_i,\mathcal M_i,J_i)_i,\ c_\sigma,\ \mathcal E,\ c_T\big).
\]
Send $(C_2,I_2,\pi_2)$. Party 1 saves its key and finishes without an acknowledgement.

Relation $\mathcal R_2$ takes \emph{both} message cores. Its witness $Z_2$ contains the
right seeds and bundle tapes, $t_i$, all generation coins of \eqref{eq:control}, $T,\sigma$,
all pad-encryption coins and the guard bundle tape. It checks the following for each lane.

\begin{enumerate}
\item Regenerate $\mathcal D_i$ and derive its terminal bits. Check every control
\eqref{eq:control} with the given $H,p$ and the witnessed $t_i$, using canonical bounded
tapes.
\item Check $J_i=T_i-(0^n,t_i,1,0)$ for precisely those $t_i$. Check $c_\sigma$ from
$\sigma$ and the public key of message 1.
\item Regenerate $\mathcal E$ on the \emph{same} $T$ and derive $\kappa$. Check
$\operatorname{Dec}_\kappa(c_T)=1$ at ordinary scale.
\end{enumerate}

The verifier never asks for a random trial preimage of $T$. An accepted malicious reply can
use any good masks. The short witness contains neither $Y$ nor its evaluation trace.

Party 0 outputs $\bot$ on a missing reply or the abort symbol. Otherwise it parses
the reply, verifies the joint proof and compares every bit of $c_T$ in each lane with
its own recomputation of~\eqref{eq:guard}. Any failure gives $\bot$. Only after all
checks pass does it decrypt $c_\sigma$, compute $A_i=J_i-S_L$ and save its key.
There is no test after private decryption. On accepted true statements the public
comparison and the extracted witness imply
\begin{equation}\label{eq:binding}
1=\operatorname{Dec}_\kappa(c_T)
 =\operatorname{Dec}_\kappa(\operatorname{Eval}(\mathcal E,C_{\mathcal P}))
 =C_{\mathcal P}(T).
\end{equation}
Thus the guard holds for the actual masks, even with arbitrary valid adversarial randomness.

\paragraph{Every-tape correctness.} For honest generation, \eqref{eq:shift} always passes
the guard, including on a failed trial. The witnesses are genuine and all honest proofs
verify on every setup tape. The pad decrypts by \eqref{eq:modulus}--\eqref{eq:encrypt} and
both sides obtain precisely the keys of Section~\ref{sec:masks}.
Equations~\eqref{eq:product}, \eqref{eq:lift} and \eqref{eq:maps} prove exact correctness.
Statistical soundness and pseudorandomness play no role in this assertion.

\section{Straight-line security}\label{sec:security}

We first give the arguments for one lane. The simulations use real-distribution setup with
the relevant extraction key retained. Intermediate experiments with simulated proof strings
are used only to compare distributions. All changes apply to bounded tests of the
\emph{joint} event of reaching a branch and distinguishing. No reduction divides by an
acceptance or marking probability. Each real direction has soundness exception at
most $2^{-a}$, hence the two together cost at most $2^{1-a}$.

\paragraph{Uniform draws.} Ideal experiments and distributional identities use exact
uniform residues. Whenever a strict polynomial-time reduction must draw one internally,
try $n$ independent uniform $b$-bit words, take the first below $P$, and use zero on
exhaustion. Each trial succeeds with probability $P/2^b>1/2$, with certainty for a
power of two. Conditional on success the word is uniform by symmetry. Couple to the
exact law until the first exhaustion. Across $T_{\rm draw}$ scalar draws, counting
$N$ per vector and summing over the lanes and simulated samples, the cost is at most
$T_{\rm draw}2^{-n}$. This convention applies to every uniform replacement below.
It is separate from the $NP/2^w$ bound for reducing generator chunks and leaves the
single honest trial in~\eqref{eq:shift} intact.

\subsection{Party 0 corrupt}\label{sec:first}

The simulator runs the first speaker on the CRS. If the first message is missing or
invalid, the simulator returns the fixed abort symbol and programs abort without
extraction. On public acceptance it extracts and checks $Z_1$, using
Section~\ref{sec:extraction} on failure. Otherwise it obtains $s,\rho$, sends an
honest reply and programs
\[
x_*=U(\rho),\qquad z_{0*}=-U(\sigma)-F(T-S)
\]
before the ideal draw and finishes the adversary's run. Here
$(T-S)_i=T_i-S_i=J_i-S_L$. In a passive run this is exactly the mask saved by party 0.

On a true accepted first statement, \eqref{eq:lift} rewrites the honest output as
$(y,x_*\odot y-z_{0*})$. It suffices to replace $y$ by an independent uniform $Y^*$ jointly
with the programmed pair and the view. First simulate the second proof, then encrypt zeros
in $I_2$. Replace the entire guard bundle by uniform using Section~\ref{sec:selection},
recomputing \eqref{eq:guard} from the new bundle and public columns. Its last key and tape
are now unused. The honest reply's remaining dependence on the mask trials and right last
secrets is through the public descriptions and the transmitted shifts $J_i$. The pad and its
encryption remain as generated. For both the actual and the independent completion, use the
same formula for $z_{0*}$, equivalently $-U(\sigma)-F((J_i-S_L)_i)$.

\paragraph{Exact first-mark decomposition.} For the argument fix all data up to the trials,
including the first message, its extracted opening, the honest right descriptions, secrets
and seeds. Conditional on these data the raw trials are independent uniform. Mark summand
$i$ when
\[
\mathcal F_i=\{U_i'-S_i\in\mathcal H_i\}.
\]
The mark belongs to the raw trial. A failed trial can give the same transmitted
shift. For every $A\in\mathcal T$,
\begin{equation}\label{eq:mark}
\Pr[A_i=A,\ \mathcal F_i\mid\text{fixed data}]
                   =\frac{\mathbf 1_{\{A\in\mathcal H_i\}}}{|\mathcal T|}.
\end{equation}

Indeed $A+S_i$ is the unique marked preimage and the upward implication after
\eqref{eq:lift} makes it a passing trial. All failed trials are unmarked, even if their
fallback value also occurs from a marked preimage. The law in \eqref{eq:mark} has total mass
$|\mathcal H_i|/|\mathcal T|$ and has not been normalized. By \eqref{eq:maskprob} the
no-mark mass is at most $\epsilon^r$ even though the arrays share the left description.

Partition a Boolean test by first mark $i$, with no earlier marks, and a residual no-mark
event. For each $i$ the following five steps compare the two weighted contributions.

\begin{enumerate}
\item Generate the other indices normally and return test value zero on an earlier mark. For
index $i$ sample $A$ uniformly over \emph{all} of $\mathcal T$, return zero outside
$\mathcal H_i$ and otherwise set $J_i=A+S_L$. By \eqref{eq:mark} and independence this gives
exactly the desired unnormalized expectation. The inner test uses only the public columns
and the sampled $A$. Neither $T_i$ nor the raw trial at this index is needed. The same
transformation holds at both genuine endpoints.
\item Replace only $\mathcal M_i$ by uniform using Section~\ref{sec:product}. All other uses
of $t_i$ and the generation coins of \eqref{eq:control} have gone. The reduction knows the
right bundle's terminal bits at this point. Use the current public columns for the inner
test, $F$ and \eqref{eq:guard}, even on dummy arrays.
\item Replace only $\mathcal D_i$ by uniform by Section~\ref{sec:selection}. Its terminal
secret has no remaining use. Earlier mark tests and all other real masks use only their own
right descriptions and the common left data.
\item Now $\lambda_i$ occurs solely in the summand $U(\lambda_i)$ of the completion. Replace
that summand by an independent uniform vector, with the sampling convention above.
Its sum with the other summands is uniform by translation even given all other data
in the test. Hence use $Y^*$ instead of the sum.
\item Reverse steps 3 and 2 with independent completion and the same tests. Use
\eqref{eq:mark} again only after the genuine arrays have returned.
\end{enumerate}

This comparison does not sample an LWE instance conditioned on a favorable event. For
example, if $\Delta_M$ bounds the target-array hybrid including \eqref{eq:top}, $\Delta_D$
the private description and $\Delta_U$ the residue generator, the total marked loss is at
most $r(2\Delta_M+2\Delta_D+\Delta_U)$. Both no-mark contributions lie in $[0,\epsilon^r]$
since they have the same genuine underlying data. Add $\epsilon^r$ and reverse the guard and
proof changes with independent completion. All losses are negligible. This also covers a
malicious first speaker choosing exceptional but valid seed and error tapes.

\subsection{Party 1 corrupt}\label{sec:second}

The simulator sends a genuine first message. It applies the entire public decision
of Section~\ref{sec:protocol}, including the missing-reply and abort cases and the
bitwise check~\eqref{eq:guard}. Rejection programs abort without extraction. On
acceptance it extracts and checks $Z_2$, using Section~\ref{sec:extraction} on failure.
On success it programs
\[
y_*=\sum_i U(\lambda_i),\qquad z_{1*}=U(\sigma)+F(T).
\]
These depend only on the public columns and the extracted right seeds, $T$ and
$\sigma$, exactly the data used by the passive party's expansion. A malicious party
need not output them. Except on extraction failure, \eqref{eq:binding} and
consistency of $J_i,c_\sigma,\mathcal M_i$ imply that the honest output on acceptance can be
written as
\begin{equation}\label{eq:completion}
\big(U(\rho),\,U(\rho)\odot y_*-z_{1*}\big).
\end{equation}
Use \eqref{eq:completion} \emph{before} changing the first message. In all subsequent
experiments, rejection is determined by parsing, public verification and equality, with the
fixed extraction-failure convention. None uses the left secret or a decrypted pad. No
property of a dummy phase is required.

Simulate the first proof and change $I_1$ to encrypt zeros. Replace $(\mathcal C,H,p)$ by
uniform, replacing the $m$ rows $[H\mid p]$ jointly with the last controls under $s$, then
earlier controls and input rows backwards. The reduction takes $H$ from the challenge when
providing the CRS. The independent second extraction secret remains available. All
adversarial data, all decisions and all programmed values are computed on the resulting
transcript. The generator seed $\rho$ now occurs only in \eqref{eq:completion}. Replace
$U(\rho)$ by a fresh uniform vector as above and reverse the preceding changes with this independent
vector. This proves the simulation, including the probability and observable consequences of
abort. The real protocol has no secret-dependent acceptance check.

\subsection{Both parties honest, with a public transcript}\label{sec:public}

First apply Section~\ref{sec:first} to an honestly following first speaker retaining its
expanded pair. This replaces the right operand by independent $Y^*$ and gives outputs
$(x,z_0),(Y^*,x\odot Y^*-z_0)$ with an honest transcript. Equivalently generate that
transcript by the honest algorithms since the extracted witness plaintext is genuine.
For the next identity keep the right operand $y_{\rm raw}$ computed from the seeds
distinct from the independent completion $Y^*$. On genuine arrays write
\begin{equation}\label{eq:publicshare}
z_0=x\odot y_{\rm raw}-U(\sigma)-F(T),
\qquad y_{\rm raw}=\sum_i U(\lambda_i).
\end{equation}
This rewrite eliminates the left secret from the output computation.

Simulate both proofs with independent setups and replace both witness ciphertexts by
encryptions of zeros. Use \eqref{eq:publicshare} throughout. Replace $(\mathcal C,H,p)$ as
in Section~\ref{sec:second}. Recompute \emph{all} dependent public quantities, right
controls, masks, guard and pad encryption from the current data. No step needs $s$. With
$[H\mid p]$ uniform, \eqref{eq:leftover} makes $c_\sigma$ replaceable by independent uniform
columns even jointly with $\sigma$, at cost at most $a\,2^{-2n-1}$ since its coins are
fresh and no longer exposed. The pad seed now occurs only in~\eqref{eq:publicshare}.
Replace its expansion by a uniform vector under the same sampling convention, making
$z_0$ uniform independently of all remaining data. Discard the internal expression for it.
Replace the now isolated $U(\rho)$ by uniform. The outputs have exactly the ideal law,
independent of the changed transcript. Reversing just the public transcript hybrids with
independent ideal outputs shows that a separate honest run suffices to simulate the public
view.

\section{Beaver triples and joint malicious setup}\label{sec:triples}

Use two independently sampled honest lanes with the same direction of communication. The
first and second proofs each cover both lanes in their prescribed order.

\begin{center}
\normalsize
\begin{tabular}{@{}clll@{}}
\toprule
\textbf{Lane} & \textbf{Party 0} & \textbf{Party 1} & \textbf{Product equation} \\
\midrule
1 & $(a_0,u_0)$ & $(b_1,u_1)$ & $u_0+u_1=a_0\odot b_1$ \\
2 & $(b_0,v_0)$ & $(a_1,v_1)$ & $v_0+v_1=b_0\odot a_1$ \\
\bottomrule
\end{tabular}
\end{center}

Each party sets $c_p=a_p\odot b_p+u_p+v_p$. Expanding the four products gives
\[
c_0+c_1=(a_0+a_1)\odot(b_0+b_1).
\]
The second lane places $b_0$ on the left. No reversal of the message order is needed.

To see joint security, a corrupt first speaker may correlate its two first cores
arbitrarily. Extract the \emph{joint} witness, simulate the one honest reply proof and
remove the joint witness encryption and both guard bundles. Conditional on the fixed first
data, honest reply randomness in the other lane can be sampled by the reduction and retained
in full. Apply the first-mark comparison of Section~\ref{sec:first} first to lane 1 then to
lane 2. At each step all terms outside the selected lane use either their original or their
already independent completion. The CRS bound \eqref{eq:top} is still averaged over the
marginal of the target $H$. With party 1 corrupt, extract the joint reply and rewrite
\emph{both} honest outputs by \eqref{eq:completion} before changing either first bundle.
Recompute the joint decision and both programmed pairs after each change. After hiding both
left bundles neither seed has any other use. Both replacements are independent, even for a
reply selected from the two first cores together. These are joint hybrids under a single
abort decision. They do not invoke concurrent composition of two standalone protocols.

The simulator programs the two local operand shares and the recombined local product share.
The two fresh opposite operands are independent uniforms and the opposite recombined product
is exactly the forced completion. With no corruption, first apply the two-lane first-speaker
comparison, then make the public transcript changes of Section~\ref{sec:public} jointly. The
four operand shares are then independent uniforms and, conditional on them, $u_0,v_0$ are
independent uniforms. Their sum plus the local product is uniform. This gives exactly the
ideal triple distribution in the last experiment. The bounded sampling cost in
Section~\ref{sec:security} counts both lanes together.

\section{Accounting for setup, storage and work}\label{sec:cost}

Write $\ell(l,h)=lD+h\nu D^2$, and let $h_G$ denote the padded depth of the generator with
ordinary bit outputs. The following counts are for one lane, apart from fixed parsing and
parameter fields.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}Yl@{}}
\toprule
\textbf{Data} & \textbf{Bits} \\
\midrule
Public $H$ & $mnk$ \\
\addlinespace[.35em]
First core & $\ell(a,h_G+1)+mk$ \\
\addlinespace[.35em]
Private right descriptions sent publicly as ciphertexts & $r\ell(a,h_G)$ \\
\addlinespace[.35em]
Two-key controls & $r\nu D_\times^2$ \\
\addlinespace[.35em]
Transmitted shifts $J_i$ & $t_T$ \\
\addlinespace[.35em]
Encrypted pad seed & $aD$ \\
\addlinespace[.35em]
Guard bundle and its output & $\ell(t_T,h_T)+D$ \\
\bottomrule
\end{tabularx}
\end{center}

Each bundle is sized by its input length and depth. Neither the width of a generator level
nor the list of $M$ tested columns is transmitted. The generation tape of an ordinary bundle
needs $(h+1)\nu+(l+h\nu D)(nk+4n)$ bits in addition to the private input. The extra $p$
errors cost $4nm$ bits. The control tapes in \eqref{eq:control} cost $r\nu
D_\times(m+nk+4n)$ bits in addition to the $r\nu$ secret bits. Mask, seed and pad coins use
$t_T$, $(r+2)a$ and $ma$ bits across the two parties. The keys can discard all proof and
setup coins. Each key keeps the data specifying the public product columns, local seeds and
$t_T$ mask bits. The agreed integer $P$ is an external input to local expansion.
Neither saved key stores a copy.

Let $s_{\rm short}=n+\lceil\log(N+1)\rceil+\lceil\log(b+1)\rceil$. Both directions
check short arrays, tape samplers and witness encryptions. Only the reply adds a
last-column decryption per lane. The circuit for \eqref{eq:augmented} additionally computes a
length-$2a$ generator. It has size $S=\mathrm{poly}(s_{\rm short})$ because
$k=O(\log(n(N+1)(b+1)))$, $h_G,h_T=\mathrm{poly}(s_{\rm short})$ and every word operation
costs polynomial time in its bit width. For direction $i$, let $S_i$ be the size of
the joint augmented circuit, $z_i=|Z_i|$ and $l_i\le6DS_i$ the commitment count.
In addition to the lane fields, charge the following bits once per direction.
\[
\begin{aligned}
 \text{Proof CRS and extraction key}\quad&
  2a+2mD+\nu D+(h_{f,i}+1)\nu D^2+D,\\
 \text{Witness ciphertext and proof}\quad&
  Dz_i+l_i(D+m+1)+O(DS_i).
\end{aligned}
\]
The second line includes every padded response slot. For triples double the lane rows
and use the two joint circuits in these formulas. Include the compact parameter and
parsing fields. Only $b$ enters either proof as ring information. Including the literal
modulus would cost $\Theta(b)$ extra public wires and $\Omega(bD)$ commitments over
the repetitions, each of $D$ bits. At fixed $N$ and $b=n^A$ with arbitrary fixed
$A$, no single degree in $s_{\rm short}$ covers that additional cost.
With the specified inputs, absolute constants $C,c_*$ bound both total communication
(including the fresh CRS) and joint saved key length by
\begin{equation}\label{eq:length}
C\,s_{\rm short}^{c_*}.
\end{equation}
For example, $c_*=40$ suffices with the following conservative circuit accounting. Write
$u=s_{\rm short}$. Treat the sampler endpoints as fixed circuit constants computed in
uniform polynomial time from $n$. There are $O(u^2)$ words of $O(u)$ bits in this table,
which can also be charged to the CRS.

\begin{itemize}
\item We have $k=O(u)$, $D,D_\times,\nu,m=O(u^2)$, $a,t_T=O(u^3)$. One generator step uses
$O(u^5)$ gates by schoolbook arithmetic, comparison with every sampler endpoint and direct
binary hashing. Since $a/g=O(n)$, a doubler uses $O(u^6)$ gates. Copies for leveling can be
added without increasing depth. Thus $h_G=O(u^7)$, and $h_T=O(u^4)$ by the word operations
of a leaf and the balanced conjunction.
\item The number of ordinary encrypted columns in the cores is $O(u^{12})$, using $r=O(u)$
and $\nu D$ columns per layer. Each has $O(u^2)$ bits and costs at most $O(u^5)$ gates to
generate, including an error. The same gate bound per column covers the $O(u^5)$ joint
columns by direct subset sums. Thus each core witness has $O(u^{14})$ bits. Encrypting each
witness bit and checking its coins in \eqref{eq:extract} costs $O(u^5)$ gates per bit or
less. The unlevelled augmented circuit can use $S=O(u^{20})$ gates including all inputs, the
extra generator and the equality checks.
\item The hash computes at most $6DS=O(u^{22})$ ordinary decryptions plus the structural
checks. Even charging $O(u^5)$ gates per entry and serial depth gives $h_f=O(u^{27})$.
Padding with copies does not increase this depth. The hash key therefore has $O(u^{33})$
bits by \eqref{eq:bundle}. Its computation may have greater width locally. Commitments and
responses take $O(u^{24})$ bits. These bounds leave slack in \eqref{eq:length}.
\end{itemize}

The degree is independent of the polynomial bounds on $N,b$. The public description
of $P,N,n$ may be supplied externally. Transmitting it once adds
$O(b+\log(N+1)+\log(n+1))$ bits outside~\eqref{eq:length}. At fixed $N$ the
modulus alone can therefore cost order $Nb$.

For $n=\lambda$, \eqref{eq:length} is $o(N\log P)$ whenever $s_{\rm short}^{c_*}=o(Nb)$, for
instance for $N\ge \lambda^{c_*+1}$ in a polynomial family. A more flexible parameterization
covers every family with $\lambda^\eta\le Nb\le\lambda^A$ for fixed $\eta,A>0$. Choose an
integer $c_*\ge 1$ majorizing the fixed circuit-size degree in \eqref{eq:length} and take
\[
n=\max\{2,\min(\lambda,\lfloor (Nb)^{1/(2c_*)}\rfloor)\}.
\]

Then $n=\lambda^{\Omega(1)}$, $N,b=\mathrm{poly}(n)$, $k=O(\log n)$ and \eqref{eq:length} is
$O(\sqrt{Nb})$. Security remains negligible in $\lambda$ since the parameter change is
polynomial in both directions. One may equivalently fix a sufficiently small positive
exponent of $\lambda$ for $n$ given $\eta$. Charging the optional public parameter
transmission preserves the little-oh bound for $N\to\infty$. These are asymptotic
communication statements. For example, with $n=2,N=128,P=2^{64}+13$, even the two-key
controls alone occupy 57,178,700 bits per lane against $Nb=8,320$ bits. The toy parameters
give no practical crossover for a small batch. A little-oh claim with bounded output size
and a growing security parameter is not intended.

A private generator tree has $O(1+Nw)$ nodes up to polynomial factors in $n,k$. Each
encrypted operation makes polynomially many word operations since $Q=8(\nu+1)$. There are
$rM$ product tables and $rM$ guard leaves. The balanced conjunction and any copy padding
cost at most another polynomial factor in $s_{\rm short}$. Local setup and full expansion
therefore each cost $O(N\,\mathrm{poly}(n,b,\log(N+1)))$ bit operations. To expand
a single coordinate after setup, evaluate only the paths supplying its $w$ bits in each tree, with the same depth
padding and final controls. Its $rw^2$ products and modular arithmetic cost
$\mathrm{poly}(n,b,\log(N+1))=\mathrm{poly}(\lambda,\log P)$ for polynomial batches. All
weights may be reduced modulo $P$ after taking the integer labels. No step factors $P$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:protocol} distributes the keys of Section~\ref{sec:masks} in two
messages and proves correctness on every tape. Section~\ref{sec:security} proves the
three required joint distribution comparisons. Section~\ref{sec:triples} extends them to
the two lanes under one abort decision. The counts above include both proofs, all CRS
fields and the saved keys, and establish the stated work and communication bounds.
\end{proof}

\section{Why one message is insufficient}\label{sec:lower}

Fix either random OLE or additive triples and either choice of sender. Security for
the chosen primitive requires simulation for \emph{both} possible single static
corruptions. The proof uses the two guarantees in separate experiments with the same
protocol.

\begin{theorem}[One-message impossibility]\label{thm:one}
Suppose $N\log P$ grows without bound. With a public CRS, independent local tapes
and no private setup, a perfectly correct protocol with at most one message cannot
realize either completion experiment of Section~\ref{sec:intro}, in either direction.
\end{theorem}

\begin{proof}
Condition on the public CRS and the sole message. Since the local tapes are independent
and there is no private setup, anyone can sample the honest receiver twice with fresh
coins on that input. Both outputs are consistent with the same honest sender output
by perfect correctness. Let $p_{\rm col}$ be the probability that they coincide,
averaged over the CRS, sender and both receiver tapes.

First corrupt the sender passively. It predicts the full honest receiver output by
sampling a receiver once. Reject abort. In the ideal experiment the fresh operand
shares are drawn after programming and hidden from the predictor. With $d=1$ for
OLE and $d=2$ for triples, the sender guarantee therefore gives
$p_{\rm col}\le P^{-dN}+\operatorname{negl}(\lambda)$.

Now corrupt the receiver and let the test check that the two reported outputs differ
and both agree with the honest sender's output. Reject abort or malformed data.
Real success is $1-p_{\rm col}$. Fix the ideal reports before completion. For OLE,
equal operands and different product shares are inconsistent. Otherwise subtraction
in a differing coordinate gives $aX=e$ with $a\ne0$ for a fresh uniform $X\in R$.
Its probability is at most $\gcd(a,P)/P\le1/2$. For triples the common quadratic
term cancels. Either the reports are inconsistent or a fresh honest operand has
nonzero coefficient, so we fix the other operand and use the same bound. Receiver
security gives $1-p_{\rm col}\le1/2+\operatorname{negl}(\lambda)$. This contradicts
the first bound since $P^{-dN}\to0$. The proof also covers a vacuous message.
\end{proof}

\section{Limits of the interface and design choices}\label{sec:limits}

We continue to work over $R=\mathbb Z/P\mathbb Z$ with $P\ge 2$, using coordinatewise
multiplication on vectors of length $N$.

\subsection{Prescribed outputs and programmable completion}\label{sec:forced}

In the ideal law of Section~\ref{sec:intro}, fixing one local output leaves one fresh
operand for OLE and two fresh operand shares for triples. Boyle et al.~\cite[Def.~12
and Thm.~16]{bcgik19} distinguish exposed-key reverse sampling from simulation with
a prescribed output. We give a direct count over residue rings for the latter
requirement. Suppose a stronger ideal dealer samples the
whole ideal law, gives the simulator only the corrupt side and keeps the honest output
hidden. Let $h$ count all bits the simulator can use to specify a valid local expansion,
including any public expansion inputs it is free to choose. Fix other public data
independently. There are fewer than $2^{h+1}$ states of length at most $h$.

\begin{proposition}[Counting bound]\label{prop:count}
Under this stronger dealer, a passive corruption can be tested with real success
probability one. Even an unbounded simulator has ideal success probability at most
\[
  \frac12+\frac{2^{h+1}}{P^{2N}}\quad\text{for OLE},\qquad
  \frac12+\frac{2^{h+1}}{P^{3N}}\quad\text{for triples}.
\]
\end{proposition}

\begin{proof}
For a passively following corrupt party 0, request its saved state, expand to $(x',z')$, and
check $z'+Z_1=x'\odot Y$. Reject abort or invalid encodings. Real success is one. The chance
that the ideal pair $(X,Z_0)$ occurs anywhere in the expansion image is at most
$2^{h+1}/P^{2N}$. For any different pair, conditional on the ideal corrupt output and the
simulator's coins, either the equation is inconsistent or some coordinate imposes $dY_j=e$
with $d\ne0$. There are at most $\gcd(d,P)\le P/2$ such residues. Thus even an unbounded
simulator succeeds with probability at most
\[
1/2+2^{h+1}/P^{2N}.
\]

Exchanging the parties makes no difference. For triples the ideal corrupt triple is uniform
on $R^{3N}$. Subtract the two consistency equations for distinct corrupt triples. The common
product of honest shares cancels. Either the claimed product changes alone or a nonzero
coefficient remains on a fresh honest operand. Conditioning on the other operand gives the
bound $1/2+2^{h+1}/P^{3N}$. These bounds rule out that stronger functionality with
$h=o(N\log P)$. They do not apply to programmable completion or to distributing genuinely
short dealer keys.
\end{proof}

Theorem~\ref{thm:one} uses receiver resampling under public setup. Private correlated
setup would invalidate that premise. Neither converse rules out a simultaneous exchange
of two messages for the programmable interface.

\subsection{How the two secrets enter the last selection}

For $N=2$ and $x=(1,1)$ a single scalar multiplier gives $(\Delta,\Delta)$. It cannot
produce $x\odot(0,1)$. More generally a fixed linear embedding of $s$ independent ring
scalars into $R^N$ has image size at most $P^s$. This is a limitation of a literal scalar
substitution. It places no lower bound on computational expansion from encrypted seeds.

A symmetric last refresh for an AND would ordinarily need both old secrets' bits under a new
key. With each owner supplying part of the new secret, generating the public control columns
then requires cross contributions. The four-message semi-honest protocol of Peng and
Wu~\cite{pwextension} obtains them by transfers and a later broadcast of bottom entries,
followed by the mask message. The scalar transfer of Wu and Peng~\cite{wp27} has no second
encrypted bit stream to process.

In the present protocol only the right old secret controls the last selection. On quarter 1
the initial table contains the left ciphertext padded by zeros in the new right coordinates.
The other entries contain zero. A column before its gadget shift is
\[
(H^\top u,\ a,\ p^\top u-a^\top t+e'),\qquad p=-Hs+e.
\]

Its phase under $(s,t,1)$ is exactly $e^\top u+e'$. Thus the right speaker can finish the
array and the masks in one reply. Two details matter.

\begin{itemize}
\item The public matrix $H$ is uniform in the CRS. The statistical estimate is for $H^\top
u$ after removing the right LWE block. If an arbitrary first speaker supplied $H=0$, a
shifted top could simply be the visible gadget contribution. A proof of a small error in $p$
by itself would give no uniform-top estimate.
\item The terminal $s$ of the left ciphertext must be the secret of the row key $[H\mid p]$.
A different secret leaves an uncontrolled inner product in the phase. In the privacy
argument for a corrupt second speaker the two collections of rows under $s$ have to be
replaced together. Replacing only the row key as if its secret were independent has no
justification.
\end{itemize}

The dependency order is left tree to $s$, right tree to its terminal bits, then those bits
into controls under $(s,t)$. Each guard and each proof hash has an unrelated chain of layer
secrets. A mask shift uses $t$ in the clear only through $T-(0^n,t,1,0)$. The proof must
eliminate this dependence before replacing \eqref{eq:control} under the right LWE secret.

\subsection{Rounding and fallback examples}

Take $B=8,L=16,q=128,E=1$. The label is $\lfloor(z+8)/16\rfloor\bmod8$.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.36\linewidth}Y@{}}
\toprule
\textbf{Situation} & \textbf{Effect on the labels} \\
\midrule
Start at $z=0$ and subtract one noiseless step & The labels are 0 and 7. Their integer difference is $-7$, which is not 1 modulo $2^{64}+13$. \\
\addlinespace[.35em]
Start at $z=23$ and subtract an encoded zero with error $-1$ & The labels are 1 and 2. The cut at 24 is reached exactly. A weak inequality at the guard boundary fails. \\
\addlinespace[.35em]
Multiply the noisy phase by a large binary weight & The error is multiplied as well. The per-bit cell guarantee no longer applies. \\
\addlinespace[.35em]
Start at $z=16$ & The label is 1 and the distance to a cut is 8. This constant phase implements the fallback for both encoded bits. \\
\bottomrule
\end{tabularx}
\end{center}

Taking a uniformly translated unguarded phase does not solve the problem. If local functions
were required to satisfy $f(x)+g(Lb+e-x)=b$ on the full phase group for both $e=0,1$, then
$b=0$ would force $g(-x)=g(1-x)$ for every $x$. Translation by 1 generates the group, so $g$
and then $f$ would be constant, impossible for $b=1$. The guard changes the support.

There is also a distributional difference between a fallback and conditioning a trial to
pass. For uniform $U$ on $\mathcal T$, good set $\mathcal G$ and fallback $T_{\rm f}$, the
probability at $T_{\rm f}$ is $(1+|\mathcal T\setminus\mathcal G|)/|\mathcal T|$. A proof
that treats the observed shifted mask as uniform on a restricted set loses that mass. Mark
the \emph{raw trial} by $U-S\in\mathcal H$. Exactly one preimage supplies the marked mass
$1/|\mathcal T|$ at each inner point. Unmarked preimages may lead to that same observation.
The first-mark test samples uniformly on the whole space and scores zero outside the inner
set. This is essential when the public columns change in an LWE comparison.

\subsection{What the reply binds and what stays local}

A decryption test of a free column can be met by a fresh encryption of one. Equality with an
evaluated column alone would also accept an evaluation of zero. Finally, a guard on some
good mask would be useless if the transmitted shift used another mask. The construction
requires all three equalities on one witness.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.48\linewidth}Y@{}}
\toprule
\textbf{Equality} & \textbf{Where it is checked} \\
\midrule
$J_i=T_i-S_{Ri}$, and the same $T$ is encrypted in the guard bundle & Short reply relation, including the generation of \eqref{eq:control} using the same $t_i$ \\
\addlinespace[.35em]
$c_T=\operatorname{Eval}(\mathcal E,C_{\mathcal P})$ bit for bit & Deterministic public computation by party 0 \\
\addlinespace[.35em]
$\operatorname{Dec}_{\kappa}(c_T)=1$, with $\kappa$ derived from the bundle generation tape & Short reply relation \\
\bottomrule
\end{tabularx}
\end{center}

Neither verifier decides acceptance by inspecting its private output. A new check involving
$S_L$ after decryption would require a fresh proof of abort privacy. In the simulations the
honest output is rewritten by completion before any public array is replaced. No assertion
of correct plaintexts is made for dummy arrays. Changing a bundle also requires recomputing
its public last column.

A circuit transcript with a positive cost per one of the $rN(b+n)^2$ leaves already loses
silence. The short relations have no such transcript. Full scans are still charged to local
work. The proof uses a fresh CRS, polynomial batch size, and a modulus $q$ that grows
polynomially with this batch. A fixed-$q$ unbounded indexed correlation function, deployable
concrete bandwidth at $N=128$, and UC security are outside the claim.

\section{Related work}\label{sec:related}

\paragraph{The closest LWE constructions.}
Peng and Wu~\cite{pwextension} already obtain exact ring OLE and triples. We use
their nonwrapping labels and first-mark argument. Wu and Peng~\cite{wp27} use
encrypted guard evaluation, proof of decryption and programmable completion for
vector OLE (VOLE), where one multiplier serves the whole vector. The last selection
in Section~\ref{sec:product} lets the second speaker generate all controls for two
varying operands. Section~\ref{sec:nizk} gives both proofs at the generator modulus.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.25\linewidth}Y@{}}
\toprule
\textbf{Exact products} & \textbf{Setup and bounds in bits for communication and joint keys}\\
\midrule
Peng--Wu~\cite{pwextension} &
Four rounds over private channels, one static passive corruption.
For OLE or triples, $O(n^4 k^8)$ with $k=O(\log(n(N+1)(b+1)))$.
Both owners use transfers.\\
\addlinespace
Wu--Peng~\cite{wp27} &
Two messages for scalar VOLE, one static malicious corruption.
$\mathrm{poly}(\lambda,\log N,\log P)$ including CRS and proofs.
The proof systems may use separate polynomial moduli.\\
\addlinespace
Theorem~\ref{thm:main} &
Two messages for random OLE or additive triples, one static malicious corruption.
$C s_{\rm short}^{40}$ including the fresh CRS and both proofs for agreed $P$.
The phase error bound rises from $E_0$ to $E=E_0+\nu D_\times(m+1)n^2$ before the integer lift.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Messages and completion.}
Boyle et al.~\cite[Thm.~8 and Cor.~9]{bcgikrs19} give two-message semi-honest
subfield VOLE from dual-LPN and base transfers. Their Corollary~18 gives a
four-message malicious protocol under dual-LPN with static leakage. In the random
oracle model, Theorems~20--21
give two-message malicious protocols with parallel base OTs. For subfield VOLE they
use static leakage and semi-homomorphic encryption, and for OT they use adaptive
leakage and correlation-robust hashing. Leakage here qualifies the assumption.
Abram et al.~\cite[p.~12]{ados22} count simultaneous publication of one message
per party as one round. Their active setup uses a random oracle.

\paragraph{Malicious OLE over a quotient ring.}
In Boyle et al.~\cite[Section~6.2, Fig.~9, p.~41]{ring} the corrupt party fixes
$(x_\sigma,z_\sigma)$ in $\mathbb F_p[X]/(F)$ before the opposite operand is sampled.
If $F$ splits into $N$ distinct linear factors, the Chinese remainder isomorphism
takes each uniform ring element to $N$ independent uniform field elements. This
gives precisely the coordinatewise OLE law over $\mathbb F_p$. Their Theorem~6.3
uses module-LPN with static leakage in the two-party computation and corruptible
single-unit-vector hybrid. The honest product identity is algebraic. For the
underlying consistency check, Claim~5.5 gives overwhelming probability of no honest
abort for nonzero payload.

For comparison, the following are the leading per-party communication terms and
separate preprocessing resources in their Theorems~6.5--6.6 (p.~48), for $N$ OLEs
or $N$ authenticated triples. Those cost statements cite module-LPN (Def.~3.2).
The static leakage qualification above comes from Theorem~6.3. For their module
rank $c$ and noise parameter $t$, put $s=ct$, $v=2s+s^2$, $l=\log N$,
$j=\log p$ and $h=(2\lambda+3)\log(2N)$. Let $V_d$ denote one length-$d$ VOLE,
$A$ an authenticated triple, $C$ a correlated OT and $B$ a bit OT.
Each row records cost items from the theorems. Instantiating the hybrids determines
the message count.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}lYl@{}}
\toprule
\textbf{Output, item} & \textbf{Correlated resources} & \textbf{Bits per party}\\
\midrule
OLE, 1 & $2sl\,C+2V_s$ & $s(l+j)$\\
OLE, 2 & $54s^2l\,C+s^2 A$ & $s^2(34l+2j)$\\
OLE, 3 & $3s^2 A+2V_{4s^2}$ (malicious line) & $s^2(h+5j)+6s^2j$\\
\addlinespace
Triples, 1 & $4sl\,C+2V_{2s}$ & $2s(l+j)$\\
Triples, 2 and 4 & $54s^2l\,B+2(s+s^2)A$ & $34s^2l+4(s+s^2)j$\\
Triples, 3 and 5 & $6vA+2V_{6v}$ & $v(h+10j)$\\
\bottomrule
\end{tabularx}
\end{center}

OLE item 3 also lists $4s^2$ OLEs and $2s^2\log(2N)$ OTs of $\lambda$-bit
strings without a qualifier. Theorem~6.5 assigns unqualified costs to both security
settings. Section~\ref{sec:cost} charges both parties' messages and setup directly,
with no supply of base correlations. Our triples have additive shares without
authentication. Abram and Scholl~\cite[Thms.~2 and 4]{as22} give multiparty
authenticated SPDZ triples over large prime fields. Their active setup uses Ring-LPN
with static leakage, a pseudorandom generator and ideal three-party distributed
point functions and randomness. The distinct expand-accumulate construction of
Boyle et al.~\cite[Fig.~13
and Lem.~5.4]{ea} gives a multiplication-triple pseudorandom correlation function
(PCF) under regular EA-LPN with pseudorandom distributed comparison and function
secret sharing (FSS) outputs, and extends to degree-two correlations.

\paragraph{Indexed generation from composite residuosity.}
Dutta et al.~\cite{dkrs26} support indexed evaluation. Our batch is fixed before
setup. We use the numbering and local notation of their full paper. For correlated OT,
$N$ denotes their native RSA modulus and $n$ their binary input length.

\begin{itemize}
\item \emph{Correlated OT setup.} Theorem~2 (p.~29) perfectly realizes key
generation in the static semi-honest ideal-OT hybrid. Figure~3 uses $n$ parallel
OTs of canonical exponent representatives modulo $N\varphi(N)$ plus the public
transfer $(N,g,k,(h_s)_{s=0}^n)$. With two-message receiver-first OT secure under
parallel composition, the transfer fits in the response and security incurs the
composed OT loss. For $|N|=2048$, $n=128$,
Table~4 gives 65.78 and 129.30 KiB for the sender and receiver keys, respectively.
The setup traffic also depends on the OT implementation.
\item \emph{Assumptions.} Theorem~3 (p.~38) assumes a binary inner-product-membership
weak pseudorandom function (PRF), a weak PRF into $\mathbb Z_N$ and sparse-power
decisional composite residuosity (DCR). Assumption~1 gives a candidate for the
first. Corollary~3 (p.~14) derives the last under DCR and the generalized Riemann
hypothesis for $N=pq$ with superpolynomial primes and $\gcd(N,\varphi(N))=1$,
using Definition~7's exponent law, polynomially bounded indices, support
excluding zero and an efficiently samplable offset.
\item \emph{VOLE.} Lemma~13 (p.~42) and Theorem~5 (p.~43) aggregate $\ell$ fixed-offset
samples to a weak PCF over $\mathbb Z_N$ with one multiplier $\Delta$ and the
coefficient-induced law. The modular equation is exact. Appendix~F.3 hashes
external labels in a random oracle. Section~4.1 discusses a target modulus $M$
using $\ell=\lceil\log M\rceil+\kappa$ binary choices. In the integer lift of
Lemma~15 (p.~45), for $0\le t=\Delta u<N$ and $v$ uniform conditional on $u,\Delta$,
the wrap probability is $t/N$. For a prime target $q$, Corollary~7 bounds the
distance by $\epsilon_{\rm lift}+q/N$ plus the errors in the reduced operands.
\item \emph{Bit products.} For weak OLE over $\mathbb F_2$, Theorem~4 (p.~39)
uses fixed-offset correlated OT over $\mathbb Z_{N'}$ and a random oracle into
the Jacobi-$+1$ subgroup $J_N^{+1}$ of a separate Blum modulus $N$. Figure~4
chooses $N'\ge 2^\lambda\Delta$ for the decryption offset $\Delta$.
For $m$ samples and $Q_H$ queries the bound adds
$\epsilon_{\rm wrap}+\epsilon_{\rm DDec}+\binom{Q_H}{2}/|J_N^{+1}|$
to the underlying weak-PCF advantage. The wrap term is at most $m\Delta/N'$,
and $\epsilon_{\rm DDec}$ measures the marginal negation-invariance error.
Corollary~6 converts two independent bit OLEs to a symmetrically shared binary triple.
\end{itemize}

\paragraph{Chosen operands and short encodings.}
In the 25 September 2026 revision, Branco, D\"ottling and Mateus~\cite[Thms.~2--3,
p.~20]{bdm20} give two-round LWE evaluation of $v_0+xv_1$ over a prime field
with decoding error $\epsilon_{\rm dec}$. They prove statistical sender privacy
against a malicious receiver and computational receiver privacy against a semi-honest
sender. Repeated replies use the same scalar $x$. The revision expressly withholds
the earlier multi-input batch claim. LogVOLE~\cite[Thm.~2 and Section~10]{nrs26}
uses Ring-LWE and a programmable random oracle for semi-honest chosen-input VOLE,
with separate extraction requirements for malicious security. Zyskind~\cite[Thms.~3.1
and 7.1]{zyskind26} gives simultaneous Ring-LWE messages for vector-scalar sharing
and outer products, with message privacy and negligible error. The short-message
bound for a vector and scalar assumes polynomially bounded dimensions and modulus.

Abram, Malavolta and Roy~\cite[Thm.~1.1, Defs.~3.2--3.3]{amr25} give simultaneous
LWE tensor encodings over $\mathbb Z_q$ with communication
$\ell\,\mathrm{poly}(\lambda)+\mathrm{poly}(\lambda,\log m)$ and a
$\mathrm{poly}(\lambda,\log m)$-bit CRS. They prove encoder privacy. Approximate
correctness allows error $\alpha\|x\|_\infty$ except with negligible probability.
The rounding argument on pp.~17--18 requires $p\mid q$ and
$p/q\in\lambda^{-\omega(\lambda)}$ and recovers the product modulo $p$ with
high probability. Taking the diagonal at
$m=\ell=N$ leaves a linear term in this upper bound. Their separate public-key PCG
sketch (p.~11) avoids that substitution. Additive homomorphic secret sharing (HSS)
over $\mathbb Z_2$ combines a hash of a function of the long input with an encoding
of a random $\lambda$-bit string. That sketch gives no bilateral malicious completion
or every-tape guarantee over arbitrary residue rings. For a general public-key PCF
route, Couteau et al.~\cite[Thm.~4]{mk} use externally secure multi-key HSS for
polynomial-size restricted multiplication straight-line programs over a finite ring and PRFs in
$\mathrm{NC}^1$.

\paragraph{Share conversion and ring range.}
Attema, Capit\~ao and Kohl~\cite{ack23} obtain exact HSS for branching programs
from polynomial-modulus LWE by detecting possible conversion errors and using
an alternative procedure. Their Theorem~2 considers a uniform additive split of
$(q/p)m+e\bmod q$ with allowed errors including $0,\pm1$ of magnitude below
$q/(2p)$. Any direct local additive conversion fails with probability at least
$p/(3q)$ for some $m,e$. Our guard restricts the
support before the integer subtraction. Li et al.~\cite[Thms.~5.1 and 5.4]{lxyy25}
obtain OLE PCGs over Galois rings and prime-power residues using FSS and QA-SD.
Known coprime prime-power factors can be combined by the Chinese remainder theorem.
Our construction requires no factorization.

Cascudo and Liu~\cite[Fig.~8 and Thm.~6]{cl26} prove security against a static malicious
adversary in the simplified UC framework for subring VOLE with a global multiplier and a key-guess query with abort,
in a single-point subring-VOLE hybrid under Galois-ring LPN with static leakage.
Liu et al.~\cite[Thms.~3.2 and 5.1]{lnxy26} give tensor generation over powers of
two using single-point vector oblivious product evaluation, then malicious convolution triples with
abort in a hybrid supplying outer products, authentication and coins.
Dong and Chen~\cite[Thms.~6.4 and 8.1]{dc26} give Beaver triples over odd prime
fields under a stationary regular Walsh assumption. Their offline simulation for
$p=2^{128}-159$ uses random OT, a coefficient functionality and a programmable
classical random oracle.

\paragraph{Programming and evaluation domains.}
Du and Srinivasan~\cite[Fig.~3 and Thm.~5]{ds26} program OLE by specifying two
PRF keys. Their construction combines expand-accumulate and sparse LPN.
At each index the two PRF values determine the operands, and the
corrupted party can supply its product share. In our completion rule the opposite
operand is still fresh when the corrupt pair is fixed. Hasler and
Reisert~\cite[Thms.~2--4]{hr25} use sparse LPN and FSS for programmable field
OLE and Beaver triples, with extensions to multiparty degree-two correlations.
For VOLE on an evaluation set $X$, Ishai, Krawczyk and Rabin~\cite[Cor.~22 and
Rems.~24--25]{ikr26} use $|X|$ sender keys and $|X|-1$ receiver keys with one
PRF evaluation per key. Puncturing compresses key storage and small prime factors
permit a Chinese remainder construction. Direct replication over a large prime
field still evaluates one term per field element.

\paragraph{Oracle query bounds.}
Couteau and Migliaro~\cite[Rem.~1, Thm.~4, pp.~13 and 22]{cm26} rule out secure
VOLE-PCFs over fields of size $|\mathbb F|=\lambda^{\omega(1)}$ under the following
conditions. Their pure black-box model allows unbounded local time and polynomially
many queries to a random oracle from a finite domain to $\mathbb F$. In their notation $K$
counts the bits of $(\Delta,\rho)$ in generation, $q_{\rm Gen}$ counts generation
queries, $m$ counts sender evaluation queries, $N$ counts samples and $Q$ is the
query budget. For polynomially bounded $N,Q$, the unconditional result requires
\[
 N\ge N_0=\lambda+2q_{\rm Gen}+
       \left\lceil\frac{2(K+\lambda)}{\log|\mathbb F|}\right\rceil,\qquad
 Q\ge\max\{Nm,m(1+mt)\}.
\]
For $\epsilon_0=1/400$, $\beta\ge1/50$ as in their Lemma~1 and
$t=O(1/(\epsilon_0\beta))$, the correctness error $\gamma$ must satisfy
$(mt+1)\gamma\ll\epsilon_0\beta/(2m)$. With negligible error, Corollary~2 (p.~24)
gives $\Omega(|\mathbb F|)$ queries per evaluation over any field under the other
hypotheses. Remark~3 covers all-at-once VOLE expansion for at least $N_0$ outputs,
using the entire expansion query count for $m$. Separately, Corollary~1 implies
that existence with conventional polynomial-time security in the stated regime
would give $\mathrm P\ne\mathrm{PSPACE}$.

Zhou~\cite[Cor.~6.6, Thm.~8.1 and Lem.~8.2]{zhou26} treats fully black-box and
semi-black-box constructions from symmetric primitives. The fixed-batch field
separation requires a scalar set with no eventual polynomial size bound and a
public, injective, efficiently decodable padded encoding of $(s_A,V_G)$ of at most
$L\log q-1$ bits for $L$ distinct public indices over $\mathbb F_q$.
For uniform scalars modulo $P$, the ring criterion for PCFs from PRFs is
polynomial boundedness of the largest prime-power factor. Our construction uses
algebraic LWE operations for two varying vectors. Theorem~\ref{thm:one} instead
counts messages under public setup.

\section{Finite checks and their scope}\label{sec:checks}

The accompanying \texttt{verify.py} uses only the Python standard library. The
README gives reproduction instructions. The tests use exact integer or rational
arithmetic and fixed seeds. The following counts distinguish operations actually
evaluated from positions that reuse the same column.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.21\linewidth}Y@{}}
\toprule
\textbf{Example} & \textbf{What the program checks}\\
\midrule
Width and ties &
Two equal-width groups agree in every parameter field except $P$. At $q=1024$
both decoders agree with the strict open arcs on all 2,048 phase-scale pairs.
The parameter check does not encode a proof statement.\\
\addlinespace
Uniform sampling &
For $P=2,3,5,6,8,9,15,16$ and $n=2,3,4$, enumeration checks conditional
uniformity, exhaustion mass and variation distance after the zero fallback.\\
\addlinespace
Integer lift &
189,600 passing combinations of phase, bit and signed error on four grids.
The upward inclusion and the two boundary examples are checked separately.\\
\addlinespace
First mark &
For $q=32$, histograms count 1,048,576 raw pairs. First, second and no mark
have masses 40,960, 39,360 and 968,256. A test accepts
$17{,}440+19{,}885+148{,}076=185{,}401$ pairs. The large fallback mass is
deliberate.\\
\addlinespace
Guard &
A two-leaf circuit with 4,063 simplified gates at depth 68 agrees with the clear
predicate on 1,024 constant phases and 512 sampled masks. Repeated encrypted
evaluations give $1,0,0,1$. Negative controls change the mask or substitute a
different accepting column.\\
\addlinespace
Proof components &
All 512 decoded lists for a false NAND example and masked labels for three true
assignments. A 1,228-gate circuit with repeated example commitments produces 20
encrypted flags. One gadget-column exclusion is checked.\\
\bottomrule
\end{tabularx}
\end{center}

The guard and proof examples use $n=1,q=1024$ and sparse control errors outside
the general parameter regime. The larger arithmetic examples use the formulas of
Section~\ref{sec:parameters} at toy dimension. The 36 parameter checks include
scale and decryption inequalities. A separate count gives the 57,178,700 bits for
the controls alone in Section~\ref{sec:cost}.

\paragraph{One coordinate.}
For $n=2$, $N=1$, $P=2^{64}+13$, $w=67$ and $k=68$, the required generator
output is a seed prefix. The program evaluates $2w^2=8{,}978$ encrypted bit pairs
individually on restricted valid top words. It skips identically zero rotations,
scans the guard in the clear, recovers the pad and runs the two local maps separately.

\paragraph{\texorpdfstring{T\kern0.04em w}{Tw}o lanes.}
For the same $P$ and $N=128$, the program evaluates generator trees in plaintext
and indexes reused encrypted terminal columns at $2rM=2{,}298{,}368$ weighted
positions. It checks forced fallback, pad recovery, both local OLE identities and
triple recombination. Further batches use $P=2,6,2^{128},2^{127}-1,3\cdot2^{96}$.
Computing a cross share directly from the product would test only recombination.
Separate small-ring enumerations check conditional completion, the two-lane law
and fiber sizes for nonunits.

These tests cover neither a long encrypted generator tree nor the complete proof
exchange. Every-tape correctness, computational security, the message lower bound
and the asymptotic costs rest on the arguments above. The examples give no
deployment parameters.

\section*{Author contributions and acknowledgments}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}